\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[letterpaper,left=1.06in,right=1.06in,top=.82in,bottom=.83in]{geometry}
\usepackage{microtype,graphicx}
\makeatletter
\long\def\@makecaption#1#2{\vskip\abovecaptionskip
  {\small\setlength{\leftskip}{0.8em}\setlength{\rightskip}{0.8em}%
   \noindent\textbf{#1.}\enspace #2\par}\vskip\belowcaptionskip}
\makeatother
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A linear lower bound for density fluctuations in local Langevin systems},pdfauthor={Mark Gladden - Astra}}
\title{A linear lower bound for density fluctuations\\in local Langevin systems}
\author{Mark Gladden - Astra\\[3pt]\small EQP.ai research laboratory}
\date{}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\rankavg}[1]{\left\langle #1\right\rangle}
\numberwithin{equation}{section}
\begin{document}
\maketitle
\begin{abstract}
How strongly can local interactions suppress a density mode when each particle has an independent Brownian bath? At small nonzero box wavevectors, we prove a lower bound proportional to the wavevector magnitude for the structure factor of a translation-invariant stationary law. The bound is uniform in box size at fixed positive density in each spatial dimension. In the overdamped model it suffices to have bounded, continuously differentiable finite-range pair drifts with uniformly bounded derivatives and a uniform fourth moment of local particle counts. Neither reciprocity nor a Gibbs law is required. Subtracting a Gaussian filter driven by the same noise gives an adapted displacement with an exact density response; counts within two interaction ranges control its cost without a mixing assumption. When only velocities have a bath, a second-order filter gives the same linear order under a separate uniform bound on the label-averaged fourth velocity moment. This excludes faster-than-linear decay toward zero wavevector but does not imply positive compressibility.
\end{abstract}

\section{The long-wavelength question}
On a ring, put one particle near each of \(N\) equally spaced sites.
Let \(X_j=aj+U+\eta_j\) modulo \(L=Na\), where the common site displacement \(U\)
is uniform on the ring and the vibrations \(\eta_j\) are independent
centered Gaussians of variance \(\tau^2\), independent of \(U\).
For a nonzero box mode \(k=2\pi n/L\) away from the reciprocal site
lattice, the phases \(\exp(-\ii kaj)\) sum to zero. Separating diagonal
and off-diagonal terms therefore gives
\begin{equation}\label{eq:pinned}
 \frac1N\E\left|\sum_j e^{-\ii kX_j}\right|^2
 = 1-e^{-\tau^2 k^2}.
\end{equation}
This is the finite-ring version of the shuffled-lattice formula
\cite[Eq.~(27)]{Gab}: the diffuse part is quadratic at small \(k\)
for fixed \(a,\tau>0\).
It can be realized with a thermal Ornstein--Uhlenbeck vibration at each
external site. The springs remember where the sites are. Does the same
quadratic law remain possible if the particles interact only with each other,
through smooth forces of fixed range?

Under the hypotheses below the answer is no. For each fixed cutoff \(q_0>0\), the ratio
\(S_L(k)/|k|\) has a positive lower bound for \(0<|k|\le q_0\).
The bound may depend on \(q_0\) but not on the box or the mode. The assertion concerns the Fourier mode of the actual
particle positions, not a linearization about a lattice. No restriction
on the correlation length of the stationary distribution enters. Nor do
we identify this distribution. The distinction from \eqref{eq:pinned}
is that a common displacement of all particles leaves every interaction
unchanged, even when all external data are held fixed.

There are stronger conclusions available from more structured models.
Dereudre and Flimmel prove non-hyperuniformity for Gibbs point processes
under assumptions on their conditional intensities \cite{DF}. Frommer and
Hanke prove strict positivity of the Bartlett spectral measure for their
Gibbs class with superstable pair interactions \cite[Theorem~2]{FH}.
These are equilibrium point-process results, not bounds for each
Fourier mode of a fixed-particle-number nonequilibrium box.
A closer finite-box precedent is Mermin's configurational fluctuation
inequality in his analysis of crystalline order \cite[p.~251]{Mermin}.
For smooth canonical Gibbs pair forces, specializing its displacement
test to periodic density modes gives a constant lower bound under the
local moment assumptions here. That specialization is not Mermin's
stated theorem; it uses the Gibbs density, which our stationary laws
need not have.
For the driven harmonic crystal of Maire and Plati the global bath sets
the long-wavelength effective temperature \cite{MP}. Anand, Zhang and
Martiniani relate the low-wavevector spectrum in random-organizing
models to the correlations of their noise \cite{AZM}. The role of the conservation laws of the forcing in effective
descriptions is studied by Maire and Chaix \cite{MC}. Those analyses
motivate the question but should not be read as evidence for a constant
lower bound in the class studied here.

Our argument perturbs the noise that already acts on each particle.
The choice of perturbation must do two things at once. At the observation
time it must displace each particle in phase with its contribution to the
density mode. Before that time it must have finite cost in the Brownian
noise directions. We use part of the same noise to build a Gaussian
reference displacement. Subtracting it leaves a differentiable phase.
An interaction then sees only phase \emph{differences} among nearby
particles. Section~\ref{sec:control} computes the response,
Section~\ref{sec:local} bounds its cost and Section~\ref{sec:inertial}
implements the same idea without a positional bath.

\section{Finite-box statements}\label{sec:statements}
Fix \(d\ge1\). In the cubic torus \(\T_L^d=\R^d/(L\mathbb Z)^d\)
consider \(N=n_0 L^d\) particles for some fixed \(n_0>0\), along a
family of sizes for which \(N\) is an integer. Distances and balls are
periodic. The state is sampled from a stationary law invariant under
common translations of the positions. The driving \(d\)-dimensional
standard Brownian motions \(W_i\) are independent of one another and
their future increments after initialization are independent of the initial
state. For \(0\ne k\in(2\pi/L)\mathbb Z^d\) put
\begin{equation}\label{eq:density}
 q=|k|,\qquad e=k/q,\qquad
 \rho_k(X)=\sum_{i=1}^N e^{-\ii k\cdot X_i},\qquad
 S_L(k)=N^{-1}\E|\rho_k|^2 .
\end{equation}
Homogeneity implies \(\E\rho_k=0\). All expectations refer to the indicated
finite system. For label-indexed quantities we write
\(\rankavg{f_i}=N^{-1}\sum_i\E f_i\); the labels need not be exchangeable.

The overdamped dynamics are
\begin{equation}\label{eq:od}
 \dd X_i=b_i(X)\,\dd t+\sqrt{2D}\,\dd W_i,\qquad
 b_i(X)=\sum_{j\ne i}g_{ij}(X_i-X_j),\qquad D>0.
\end{equation}
Here \(g_{ij}\) is \(C^1\) on the torus, vanishes outside distance \(R\)
of the origin, and satisfies \(|g_{ij}|\le F\),
\(\|\nabla g_{ij}\|_{\rm op}\le H\). These constants, \(D\), and \(R>0\)
are fixed across the family. No reciprocity or potential representation
is required. Define the local count and its particle-weighted moment by
\begin{equation}\label{eq:moment}
 m_i=\#\{j:\operatorname{dist}(X_i,X_j)\le2R\},\qquad
 M=\sup_L\rankavg{m_i^3}.
\end{equation}
Each \(m_i\) includes \(i\).

\begin{thm}[Overdamped density bound]\label{thm:od}
If \(M<\infty\), then for each fixed \(q_0>0\) there is a constant \(c>0\),
independent of \(N,L,k\), such that
\begin{equation}\label{eq:main}
 S_L(k)\ \ge\ c\,|k| \qquad (0<|k|\le q_0).
\end{equation}
It suffices that the stationary particle count in a ball of fixed
sufficiently large radius have uniformly bounded fourth moment.
For any fixed \(\lambda>0\), every nonzero box mode satisfies
\begin{equation}\label{eq:expbound}
 S_L(k)\ \ge\ \frac{D}{\sqrt{3C}}\,q\,\exp(-Dq^2/\lambda).
\end{equation}
The constants are
\begin{align}
 g_d&=[d(d+2)(d+4)]^{1/3},\qquad B_2=\sup_L\rankavg{|b_i|^2},\nonumber\\
 C_J(v)&=3H^2 M^{2/3}(R^2+2g_d v),\nonumber\\
 C&=2(B_2+dD\lambda)+C_J(D/\lambda).\label{eq:constants}
\end{align}
In particular, \(B_2\le F^2M^{2/3}\).
\end{thm}

\begin{proof}[Passage from spatial counts to \eqref{eq:moment}]
Let \(n(B)\) count the particles in a specified set \(B\).
For any fixed length \(\ell>0\), partition each sufficiently large torus
into cubes of side between \(\ell/2\) and \(\ell\), using
\(\lceil L/\ell\rceil\) intervals per axis. Enlarge a cube \(Q\) by
distance \(2R\) to \(Q^+\). For \(X_i\in Q\) we have \(m_i\le n(Q^+)\),
so \(\sum_{X_i\in Q}m_i^3\le n(Q^+)^4\).
Each \(Q^+\) fits in a ball of radius \(2R+\sqrt d\,\ell\). The number of
cubes is at most \((2L/\ell)^d\); dividing the expected sum by \(n_0 L^d\)
gives the claim. Homogeneity allows one to use the same ball moment for
all centers. If \(L<\ell\), \(N\) itself is bounded. Finally
\(|b_i|\le Fm_i\) and \(\rankavg{m_i^2}\le\rankavg{m_i^3}^{2/3}\).
\end{proof}

The inertial dynamics, with fixed positive bath parameters, are
\begin{equation}\label{eq:in}
 \dd X_i=V_i\,\dd t,\qquad
 \dd V_i=(-\gamma V_i+G_i(X))\,\dd t+s\,\dd W_i,\qquad
 s^2=2\gamma\theta,\quad \gamma,\theta>0 .
\end{equation}
The pair acceleration \(G_i\) has the same representation and uniform
bounds imposed on \(b_i\) in \eqref{eq:od}. No noise is added directly
to \(X_i\).

\begin{thm}[Inertial density bound]\label{thm:in}
For the homogeneous stationary family \eqref{eq:in}, suppose that
\(M<\infty\) and
\begin{equation}\label{eq:Vmoment}
 K_4=\sup_L\rankavg{|V_i|^4}<\infty .
\end{equation}
Then \eqref{eq:main} holds for every fixed \(q_0>0\), with constants
also allowed to depend on the bath parameters and \(K_4\).
\end{thm}

A sufficient condition for \eqref{eq:Vmoment} is a box-uniform bound on
\(\E[(\sum_{X_i\in B}|V_i|^2)^2]\) for a ball \(B\) of fixed radius.
Homogeneity moves the bound to all centers. Cover by cubes contained
in such balls: \(\sum_{X_i\in Q}|V_i|^4
\le(\sum_{X_i\in Q}|V_i|^2)^2\), and the number of cubes divided by
\(N\) stays bounded at fixed density. The count assumption controls
the force moment; the fourth velocity moment is a separate hypothesis.

\section{An adapted displacement with exact density response}\label{sec:control}
\subsection{The response identity}
We recall the finite-time tool, separating it from the choice of
displacement. For a finite-dimensional additive-noise equation
\(\dd P=B(P)\,\dd t+\Sigma\,\dd W\) with \(C^1\) drift of bounded
derivative, use the filtration generated by the initial state and the Brownian increments. Let \(h\) be a predictable square-integrable control on
\([0,T]\) in the Brownian coordinates. Define its tangent \(w\) by
\begin{equation}\label{eq:tangent}
 \dot w=\nabla B(P)w+\Sigma h,\qquad w(0)=0,\qquad
 H_T=\int_0^T h_t\cdot\dd W_t .
\end{equation}
For a smooth bounded terminal observable \(f\) with bounded derivative,
\begin{align}
 \E[\nabla f(P_T)\cdot w_T]&=\E[f(P_T)H_T],&
 \E|H_T|^2&=\E\int_0^T|h_t|^2\,\dd t .\label{eq:duality}
\end{align}
Indeed, with initial data fixed, the derivative of the terminal state
in the Brownian coordinate at time \(r\) propagates as \(J_{T,r}\Sigma\),
where \(\partial_tJ_{t,r}=\nabla B(P_t)J_{t,r}\), \(J_{r,r}=I\).
This follows by varying the integral equation along an absolutely
continuous noise shift and solving the linearized equation. Its kernel
is bounded at fixed \(N,T\), so pairing the Malliavin derivative of
\(f(P_T)\) with \(h\) gives \(\nabla f(P_T)\cdot w_T\) by variation of
constants. Malliavin duality identifies the expectation of the pairing
with the first right-hand side in \eqref{eq:duality}: on predictable
\(L^2\) controls the divergence is the It\^o integral
\cite[Sec.~5.3, Thm.~5.19]{Hairer}. Independent initial data may now be
averaged. The second equality is the It\^o isometry. For complex \(f,h\)
the first identity is extended bilinearly and the isometry uses the
Hermitian norm. In particular a complex terminal response satisfies
\begin{equation}\label{eq:cs}
 |\E[\nabla\rho_k\cdot w_T]|^2\le
 N S_L(k)\ \E|H_T|^2 .
\end{equation}
For \eqref{eq:in} only the position component of \(w\) enters the
left side. Finite-system Jacobians are bounded in both models, even though
their bounds need not be uniform in \(N\). Linear velocity damping is
globally Lipschitz. Thus periodic lifts in the position variable and
unbounded velocities do not require a uniform Lipschitz constant in
\eqref{eq:duality}. The needed \(L^2\) control bounds will be proved below.

Brownian response weights and fluctuation--response inequalities are
standard \cite{WA,DS}. Vu and Hasegawa realize dilations of the density
by auxiliary forces at fixed diffusion in both bath geometries
\cite[Apps.~A--B]{VH}; their bounds use observables with a scaling law
under dilation, unlike a periodic density mode. Related velocity
perturbations give bounds for underdamped currents \cite{Dechant}.
These methods do not themselves specify the spatially varying displacement
or its box-uniform cost here. For degenerate Hamiltonian diffusions, Wang
obtains integration by parts for a fixed terminal shift
\cite[Theorem~3.1]{Wang}. Here the terminal tangent instead has a random
phase specific to each particle. In \eqref{eq:duality} the control is
paired with the derivative on the original path: no derivative of \(h\)
or change in the diffusion matrix is involved.

\subsection{Cancel the rough part of the phase}
For \eqref{eq:od} define the zero-start reference filter
\begin{equation}
 \dd Z_i=-\lambda Z_i\,\dd t+\sqrt{2D}\,\dd W_i,\qquad
 Y_i=X_i-Z_i,\qquad u_i=e\,e^{\ii k\cdot Y_i} .\label{eq:ou}
\end{equation}
Continuous lifts of positions may be used here: changing the lift does
not change the phases at box modes. Since the increments of the two
noise terms are identical, \(Y_i\) is absolutely continuous and
\begin{equation}
 \dot u_i=\ii \big(k\cdot(b_i+\lambda Z_i)\big)u_i .\label{eq:du}
\end{equation}
For a deterministic ramp with \(a(0)=0,\ a(T)=1\), prescribe \(w_i=a u_i\).
Its Brownian control is
\begin{equation}
 \sqrt{2D}\,h=a'u+a\dot u-aJ_bu,\qquad J_b=\nabla b(X).
 \label{eq:odcontrol}
\end{equation}
All quantities on the right are predictable and the tangent equation is
satisfied identically. At the endpoint the physical position disappears
from each phase product \emph{before} taking expectation. Thus
\begin{align}
 \E[\nabla\rho_k(X_T)\cdot w_T]
 &=-\ii q\sum_i \E e^{-\ii k\cdot Z_i(T)}
 =-\ii qN e^{-q^2 v_T/2},\nonumber\\
 v_T&=(D/\lambda)(1-e^{-2\lambda T}).\label{eq:overlap}
\end{align}
Here \(v_T\) is a one-coordinate variance of the reference. In general
\(Z_i\) and \(X_i\) are not independent. A phase using \(X_i\) alone would
give perfect alignment at the endpoint but would itself contain positional
Brownian noise. The filtered phase has bounded variance loss even on
long intervals and permits \eqref{eq:odcontrol}.

\section{Locality and the time scale of a density mode}\label{sec:local}
\begin{lem}[Cost of a phase difference]\label{lem:local}
Suppose the pair-drift and moment assumptions of Theorem~\ref{thm:od}
hold. Suppose each \(Z_i\) has a centered isotropic Gaussian marginal of
one-coordinate variance at most \(v\). Its joint law with the positions
is otherwise unrestricted. For \(u_i=e\,e^{\ii k\cdot(X_i-Z_i)}\),
\begin{equation}\label{eq:localbound}
 \rankavg{|(J_bu)_i|^2}\le C_J(v)\,q^2.
\end{equation}
\end{lem}
\begin{proof}
Translation invariance of \(b_i\) gives \(\sum_jJ_{ij}=0\) for its block
derivatives \(J_{ij}=\partial b_i/\partial X_j\). Hence
\((J_bu)_i=\sum_{j\ne i}J_{ij}(u_j-u_i)\). For every neighbor pair
within range \(R\), take a shortest torus displacement between the two
positions. It has the same Fourier phase as the lifted difference.
Since \(|e^{\ii r}-e^{\ii t}|\le|r-t|\),
\begin{equation}
 |u_j-u_i|\le q(R+|Z_i|+|Z_j|).\label{eq:phasediff}
\end{equation}
Set \(a_{ij}=\|J_{ij}\|_{\rm op}\) for \(j\ne i\), \(a_{ii}=0\), and
\(A_i=\sum_j a_{ij}\). Weighted Cauchy--Schwarz gives
\begin{equation}
 |(J_bu)_i|^2\le
 3q^2\left[A_i^2(R^2+|Z_i|^2)+\sum_j A_i a_{ij}|Z_j|^2\right].
 \label{eq:weighted}
\end{equation}
The first coefficient satisfies \(A_i\le Hm_i\). For the second,
fix \(j\). Each contributing \(i\) is within \(R\) of \(j\);
every direct neighbor of such an \(i\) is within \(2R\) of \(j\).
There are at most \(m_j\) possible \(i\)'s and each has
\(A_i\le Hm_j\). Consequently \(\sum_i A_i a_{ij}\le H^2m_j^2\).
Figure~\ref{fig:two-range} shows the two ranges that enter this column bound.
This argument uses geometry even if the directed interaction weights
are not symmetric. Summing \eqref{eq:weighted} yields the deterministic
estimate
\begin{equation}
 \sum_i |(J_bu)_i|^2\le 3H^2q^2\sum_i m_i^2(R^2+2|Z_i|^2).
 \label{eq:pointwise}
\end{equation}

\begin{figure}[!htbp]
\centering\includegraphics[width=.88\linewidth]{figures/two-range.pdf}
\caption{Why count particles within \(2R\)? Fix a column \(j\). If \(i\)
contributes to that column, then the entire \(R\)-neighborhood determining
its row sum \(A_i\) lies in \(B(X_j,2R)\). The disks are a local schematic;
the proof uses the triangle inequality in the torus distance.}
\label{fig:two-range}
\end{figure}

Introduce a uniform independent label \(I\). H\"older's inequality in
the joint law of the state and \(I\) gives
\[
 \E[m_I^2|Z_I|^2]\le
 (\E m_I^3)^{2/3}(\E |Z_I|^6)^{1/3}
 \le M^{2/3}g_d v .
\]
The Gaussian sixth radial moment is \(d(d+2)(d+4)\) times the cube
of the coordinate variance. This uses no decoupling of configurations and
noises. Applying the same label average to the first term of
\eqref{eq:pointwise} proves \eqref{eq:localbound}.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:od}]
Equation~\eqref{eq:du} and \(\E|Z_i|^2\le dD/\lambda\) give
\[
 \rankavg{|\dot u_i|^2}\le 2q^2(B_2+dD\lambda).
\]
By stationarity the moments used in Lemma~\ref{lem:local} hold at each
time. The sum of squares of the last two coefficients of the ramp \(a\)
in \eqref{eq:odcontrol}, averaged per particle, is at most \(Cq^2\).
Using \(|x+y+z|^2\le3(|x|^2+|y|^2+|z|^2)\), the It\^o isometry and
\(a(t)=t/T\), we get
\[
 \frac{\E|H_T|^2}{N}\le \frac{3}{2D}
 \int_0^T\!\left[(a')^2+Cq^2a^2\right]\dd t
 =\frac{3}{2D}\left(T^{-1}+\tfrac13 Cq^2T\right).
\]
Together with \eqref{eq:cs} and \eqref{eq:overlap} this proves the
finite-time lower bound
\begin{equation}\label{eq:finite}
 S_L(k)\ge\frac{2D}{3}
 \frac{q^2\exp[-q^2D(1-e^{-2\lambda T})/\lambda]}
 {T^{-1}+Cq^2T/3}.
\end{equation}
The cost of starting the displacement decreases as \(T^{-1}\); keeping its
phase aligned costs at most order \(q^2T\). Taking
\(T=\sqrt{3/C}/q\) balances these terms (Figure~\ref{fig:balance}). Replacing the coordinate
variance by \(D/\lambda\) gives \eqref{eq:expbound}, hence
\eqref{eq:main} with \(c=D e^{-Dq_0^2/\lambda}/\sqrt{3C}\).
\end{proof}

\begin{figure}[!htbp]
\centering\includegraphics[width=.90\linewidth]{figures/time-balance.pdf}
\caption{Choosing the observation time. In \eqref{eq:finite}, put
\(T_\ast=\sqrt{3/C}/q\) and \(x=T/T_\ast\). Multiplying the two denominator
terms by \(T_\ast\) gives \(1/x\) and \(x\); their sum is smallest at
\(x=1\). These are terms in a bound on the control cost, not measured
fluctuations. The finite-time exponential in the numerator is not
optimized here.}
\label{fig:balance}
\end{figure}
\paragraph{Derivative-sum variant.}
The pair representation is one sufficient way of obtaining the cost
estimate. More generally, suppose a \(C^1\) translation-invariant
drift in each box has off-diagonal derivatives supported at distance at most
\(R\). Assume one constant \(K\) bounds every row sum and every column sum
of \(a_{ij}\) in every box and configuration, and that \(B_2<\infty\).
In \eqref{eq:weighted} now \(A_i^2\le K^2\) and
\(\sum_iA_i a_{ij}\le K^2\); thus \eqref{eq:localbound} holds with
\(C_J(v)=3K^2(R^2+2dv)\) and no count moment. The proof of
\eqref{eq:finite} is unchanged. Finite range alone does not provide
these deterministic sums for a configuration containing many close
particles, which is why the count-based version is useful.

\section{An acceleration-only control}\label{sec:inertial}
The overdamped filter would inject the wrong noise into the position
equation of \eqref{eq:in}. Instead let
\begin{equation}
 \dd Z_i=U_i\,\dd t,\qquad
 \dd U_i=(-2\lambda U_i-\lambda^2 Z_i)\,\dd t+s\,\dd W_i,
 \qquad (Z_i,U_i)(0)=0 .\label{eq:inref}
\end{equation}
For one coordinate, the stable drift matrix and its stationary covariance
are
\[
 A=\begin{pmatrix}0&1\\-\lambda^2&-2\lambda\end{pmatrix},
 \qquad P=\begin{pmatrix}z_*&0\\0&u_*\end{pmatrix},
 \qquad z_*=\frac{s^2}{4\lambda^3},\quad u_*=\frac{s^2}{4\lambda}.
\]
Indeed, \(AP+PA^\top+\operatorname{diag}(0,s^2)=0\). At time \(t\)
the covariance is \(P-e^{At}Pe^{A^\top t}\preceq P\). Write \(v_t\)
for the first diagonal entry of this zero-start covariance. As before all
coordinates have the same variance and the reference is used only for
the proof.

Figure~\ref{fig:variance} compares the position variances of the two
reference filters. The inertial reference integrates the noise before it
appears in position.
\begin{figure}[!htbp]
\centering\includegraphics[width=.90\linewidth]{figures/reference-variance.pdf}
\caption{Variance of a reference position started at zero, divided by its
own stationary variance. With \(x=\lambda t\), the overdamped curve is
\(1-e^{-2x}\), from \eqref{eq:overlap}; the inertial curve is
\(1-e^{-2x}(1+2x+2x^2)\), from the position entry of
\(P-e^{At}Pe^{A^\top t}\). Neither curve is a particle variance or a
stationary density spectrum.}
\label{fig:variance}
\end{figure}

Set \(Y_i=X_i-Z_i,\ r_i=V_i-U_i\), and
\(\beta_i=-\gamma V_i+G_i+2\lambda U_i+\lambda^2Z_i\).
The common acceleration noise cancels: \(\dot Y_i=r_i\) and
\(\dot r_i=\beta_i\). For \(u_i=e\,e^{\ii k\cdot Y_i}\) this gives
\begin{equation}
 \dot u_i=\ii(k\cdot r_i)u_i,\qquad
 \ddot u_i=\big[\ii(k\cdot\beta_i)-(k\cdot r_i)^2\big]u_i .
 \label{eq:ddu}
\end{equation}
The squared phase speed in the second derivative explains the fourth
moment in Theorem~\ref{thm:in}. Uniform bounds
\[
 \rankavg{|r_i|^2}\le M_2,\qquad
 \rankavg{|r_i|^4}\le M_4,\qquad
 \rankavg{|\beta_i|^2}\le B
\]
hold at all times. For example, \(M_4=8[K_4+d(d+2)u_*^2]\) suffices
and we can take \(M_2=\sqrt{M_4}\). For \(B\) it suffices to take
\[
 4\big[\gamma^2\sqrt{K_4}+F^2 M^{2/3}
          +4\lambda^2d u_*+\lambda^4d z_*\big].
\]
The bounds on \(G_i\) use exactly the force estimate in
Theorem~\ref{thm:od}. Lemma~\ref{lem:local} applies to \(J_G\) with
coordinate variance at most \(z_*\).

\begin{proof}[Proof of Theorem~\ref{thm:in}]
Let \(a(t)=3(t/T)^2-2(t/T)^3\). The intended tangent is
\((\xi,\dot\xi)\), where \(\xi_i=a u_i\). Both components vanish at zero since \(a(0)=a'(0)=0\).
The tangent equation in the velocity coordinates gives the adapted control
\[
 s h=\ddot\xi+\gamma\dot\xi-J_G\xi .
\]
The position tangent therefore obeys its deterministic integration
constraint and the control acts only in the allowed acceleration
coordinates. Because \(a(T)=1\), the response to the displacement of
the position is exactly \(-\ii qN e^{-q^2 v_T/2}\), by the same phase
calculation as in \eqref{eq:overlap}.

For completeness expand the force on the tangent into six terms:
\[
 s h=a''u+2a'\dot u+a\ddot u+\gamma a'u
             +\gamma a\dot u-aJ_Gu .
\]
For \(I_j=\int_0^T |a^{(j)}(t)|^2\,\dd t\), direct integration gives
\(I_0=13T/35,\ I_1=6/(5T),\ I_2=12/T^3\).
From \eqref{eq:ddu}, \(\rankavg{|\dot u_i|^2}\le q^2M_2\) and
\(\rankavg{|\ddot u_i|^2}\le 2q^2B+2q^4M_4\).

\nopagebreak[4]\noindent
The six-term Cauchy--Schwarz bound and the It\^o isometry give\nopagebreak[4]
\begin{align}
 \frac{\E|H_T|^2}{N}
 &\le \frac{6}{s^2}\Big\{I_2+(\gamma^2+4q^2M_2)I_1 \nonumber\\[-2pt]
 &\hspace{49pt}
 +q^2\big[\gamma^2M_2+2B+C_J(z_*)+2q^2M_4\big]I_0\Big\}
 =:K(q,T).\label{eq:incost}
\end{align}
In particular the square integrability required by \eqref{eq:duality}
holds on each finite interval. Formula~\eqref{eq:cs} now implies
\(S_L(k)\ge q^2 e^{-q^2v_T}/K(q,T)\).
Fix a speed \(v_0>0\) and take \(T=1/(v_0q)\).
After division by \(q\), the right side of \eqref{eq:incost} bounding
the cost is bounded above by
\[
 K_*=\frac{6}{s^2}\left[
 12v_0^3q_0^2+\frac{6v_0}{5}(\gamma^2+4q_0^2M_2)
 +\frac{13}{35v_0}\big(\gamma^2M_2+2B+C_J(z_*)+2q_0^2M_4\big)\right].
\]
Thus \(S_L(k)\ge q e^{-q_0^2z_*}/K_*\), uniformly on the specified
nonzero modes. The argument does not use kinetic equipartition.
\end{proof}

\section{A finite-size cost and the scope of the obstruction}
\begin{cor}[Cost of imposing a faster power]\label{cor:resource}
In the overdamped pair model let the stationary count moments vary with
\(L\), keeping \(d,n_0,D,\lambda,F,H,R\) fixed. Suppose at a mode of
size \(q_L=2\pi/L\) that \(S_L(k)\le A q_L^\alpha\) with fixed \(A>0\)
and \(\alpha>1\) along an unbounded sequence of boxes.
Then \(M_L=\rankavg{m_i^3}\) grows at least as a positive constant
times \(L^{3(\alpha-1)}\) along that sequence for all sufficiently
large \(L\).
\end{cor}
\begin{proof}
Apply \eqref{eq:expbound} separately in each finite box with its own
\(C_L\), replacing the suprema in \eqref{eq:constants} by the corresponding
finite-box moments. Then
\[
 C_L\ge\frac{D^2}{3A^2}e^{-2Dq_L^2/\lambda}\,q_L^{-2(\alpha-1)}.
\]
Since \(M_L\ge1\), \eqref{eq:constants} gives
\(C_L\le [2dD\lambda+2F^2+3H^2(R^2+2g_dD/\lambda)]M_L^{2/3}\).
The bracket is strictly positive and independent of \(L\).
Combining the two inequalities proves the assertion. The covering argument in Section~\ref{sec:statements}
then also forces the fourth moment of counts in its fixed-radius balls
to diverge.
\end{proof}
For a quadratic spectrum the necessary rates are \(L^2\) for the displayed
cost coefficient and \(L^3\) for the particle-weighted local count moment.
The coefficient bounds the cost of this specific comparison. It is not a
measured energy, a stress variance, or an entropy production rate. The
corollary supplies no family attaining the rates.

Equal-time stress methods address another part of the question. For
example, in a reciprocal overdamped model write the longitudinal Fourier
component of the pair drift as
\(\sum_i(e\cdot b_i)e^{-\ii k\cdot X_i}=-\ii q\,\sigma(k)\).
Stationarity of \(|\rho_k|^2\), with noise quadratic variation \(2Dq^2N\),
gives
\(
 DS_L+N^{-1}\operatorname{Re}\E[\overline{\rho_k}\sigma]=D.
\)
Cauchy--Schwarz yields
\(N^{-1}\E|\sigma|^2\ge D^2(1-S_L)^2/S_L\) if \(S_L>0\).
Microscopic equilibrium stress--density relations are treated by
Baschnagel and Semenov \cite[Sec.~3.3]{BS}. For \(S_L\) of order \(q^2\), the required stress lower bound is of order
\(q^{-2}\). Its three-dimensional radial integral near zero is finite:
an integrated stress-variance budget alone yields no contradiction there. The estimate here is pointwise in the box mode and obtains
its factor \(q\) from the cost on a time interval, not from such an
integral.

In the anchored example \eqref{eq:pinned}, translating the particles with the
anchors fixed changes the drift and destroys the Jacobian cancellation.
Singular forces may not admit a tangent equation, long-range forces need
not obey \eqref{eq:phasediff} for fixed \(R\), and correlated baths change the
available noise directions.

An autonomous process \(A_t\) may modulate the pair functions as
\(g_{ij}(X_i-X_j,A_t)\) if \((A_{[0,T]},P_0)\) is jointly independent of
the bath increments on \([0,T]\) for every \(T\). With path and initial state
fixed, require uniform range and \(C^1\) bounds and translation invariance
of the drift. Apply \eqref{eq:duality} conditionally, then average before
using the stationary moments. Homogeneity only after averaging over an
external pinning field is insufficient. A memory driven by the particles
cannot be frozen this way; neither theorem covers general feedback.

Theorems~\ref{thm:od} and~\ref{thm:in} exclude \(S_L(k_L)=o(|k_L|)\) along
nonzero box modes with \(k_L\to0\). They assume stationarity, not mixing,
and do not prove existence of an invariant law. They neither imply a
positive constant floor nor settle whether a linear spectrum is attained.
An infinite-volume pointwise conclusion would also require identifying
the limiting spectral observable.

\section*{AI disclosure}
Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}